\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,array,graphicx,booktabs,microtype}
\usepackage[margin=27mm,headheight=14pt,headsep=14pt,footskip=27pt]{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{pine}{HTML}{145E57}
\definecolor{charcoal}{HTML}{171D20}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\panel}[1]{\par\smallskip\noindent{\color{pine}\sffamily\bfseries #1}\par\nobreak\smallskip\noindent}
\newcommand{\heading}[1]{\section*{\color{pine}#1}\noindent}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\sffamily\color{pine}THE FAE FIREHOUSE\hfil MATHEMATICS\quad /\quad MARKED RIMS}\let\@evenhead\@oddhead\def\@oddfoot{\footnotesize\sffamily\color{pine}Reading edition 01\quad /\quad 1 January 2027\hfil One rule for nine rims\quad /\quad \thepage}\let\@evenfoot\@oddfoot}
\makeatother
\hypersetup{pdftitle={One rule for nine rims: Exact counts and a four-digit reading at two depths},pdfsubject={Mathematics: reading edition},pdfauthor={}}
\begin{document}
\color{charcoal}
{\color{pine}\hrule height 1pt}\vspace{12pt}
{\fontsize{23}{27}\selectfont\bfseries One rule for nine rims\par}
{\sffamily\large\color{pine}Exact counts and a four-digit reading at two depths\par}
\medskip
\smallskip
{\small\textbf{Abstract.} Nine marked rims have six ordered slots each. A single integer pair generates their three odd-slot widths. We show that the complete triple gives the rim and every positive depth uniquely. When the reader sees only decimal units, four individual readings at two depths identify the rim and the starting phase modulo twenty. Three readings cannot suffice, even with adaptive choices of slot and offset. The result concerns the specified width laws, not arbitrary unmarked curves.\par}
\medskip
\heading{Keep the mark}
A rim comes with a starting edge and a direction. Keep both, and number the original slots from zero through five. At depth $n$, count the symbols descended from each slot separately. The point of this exercise is to identify the original rim without reading all of the refined word. The observations are counts, not Euclidean lengths. The motivation is the directed-edge description of the CASPr tiling \cite{caspr}; all labels and width data needed for the claims are given here.

Here are the nine ordered roots. Each entry names a directed symbol. Choosing another starting slot or reversing the order changes the observation problem.
\[
\begin{array}{c|rrrrrr@{\qquad}c|rrrrrr}
 &0&1&2&3&4&5&&0&1&2&3&4&5\\ \hline
 \Gamma&1&2&59&31&20&23&\Delta&54&14&41&6&63&89\\
 \Theta&54&14&70&18&52&23&\Lambda&54&14&41&6&75&23\\
 \Xi&1&38&70&18&52&23&\Pi&1&38&41&6&75&23\\
 \Sigma&78&14&41&6&63&34&\Phi&54&14&41&42&52&23\\
 \Psi&1&38&41&42&52&23&&&&&&&
\end{array}
\]
For each symbol $e$ specify an initial width $W_e(0)=1$, a width $l_e=W_e(1)$ and a signed tag $s_e$. The following table and recurrence define all six observations of all roots.
\[
\begin{array}{rl}
(l_e,s_e)&e\\\hline
(2,1)&14,18,20,23\\
(3,1)&1,2,6\\
(3,0)&78,89\\
(4,0)&38,41,42\\
(5,0)&31,34,52,54,59,63\\
(6,-1)&70,75
\end{array}
\qquad W_e(n+2)=4W_e(n+1)+W_e(n)-2s_e.
\]
For context, a substitution produces this recurrence if it preserves the sum of tags and the length of each twice-substituted letter is $4l_e+1-2s_e$. Summing the two identities over a word proves the recurrence by concatenation, with its invariant tag sum. What follows uses the width data, not the order of children inside a substituted letter.

\newpage
\heading{A pair generates all the observations}
Start from $(p_0,q_0)=(0,1)$ and apply $(p,q)\mapsto(q,p+4q)$. At any depth put
\[
        A=q-p,\qquad B=q+p,\qquad a=(A+1)/2,\qquad b=(B+1)/2.
\]
The pair always has opposite parities, since the transition exchanges them modulo two. Each of the following three-letter codes is an ordered triple, not a product. Case matters.
\[
\begin{array}{c|ccc@{\quad}c|ccc@{\quad}c|ccc}
 &1&3&5&&1&3&5&&1&3&5\\ \hline
 \Theta&a&a&a&\Lambda&a&b&a&\Phi&a&q&a\\
 \Xi&q&a&a&\Pi&q&b&a&\Psi&q&q&a\\
 \Gamma&b&B&a&\Delta&a&b&A&\Sigma&a&b&B
\end{array}
\]
\begin{lemma}
The three entries in each row are the widths of slots $1,3,5$ at the indicated depth. All five column functions are needed if every slot is represented by a single fixed function.
\end{lemma}
\begin{proof}
The sequences $p,q$ and their sums and differences satisfy $U_{n+2}=4U_{n+1}+U_n$. Thus $A,B,q$ have tag zero, while $(1+A)/2$ and $(1+B)/2$ have tag one in the width law. At zero all entries are one. At one the values of $(a,b,q,A,B)$ are $(2,3,4,3,5)$, and their tags are $(1,1,0,0,0)$. Comparing the root and symbol tables gives the same two initial values and tag in every position. Induction proves equality. At depth two the five values are $7,11,17,13,21$ and all occur. The last assertion concerns distinct streams, not a minimum number of state variables.
\end{proof}

\begin{theorem}[Full counts]
At positive depth the ordered triple identifies both the root and the depth.
\end{theorem}
\begin{proof}
For $n\ge1$, $q\ge4p$ and $p\ge1$. Substitution yields $a<b\le A<q<B$; for the weak inequality use $q\ge3p+1$. The nine triples remain distinct even if $b=A$: in the row of $\Delta$, the last symbol is then still different from $a$ and $B$. The smallest next value is $a'=a+B>B$. Hence the intervals containing all observations at different positive depths are disjoint.
\end{proof}
For $\Phi$, successive triples are $(1,1,1),(2,4,2),(7,17,7),(28,72,28)$. At zero there is no distinction between roots.

\newpage
\heading{When only the units survive}
A probe selects a slot and a nonnegative offset from a common unknown starting depth. It reports the units digit of that width. Later probes may depend on earlier answers. We seek the root and the starting depth modulo twenty, not the absolute depth.

\begin{theorem}[Four probes suffice]
Read slot five first and call its digit $d$. Use the table below to choose a delay $k$. At that offset read slots one, three and five in order. Keep the initial digit, including a leading zero. These four digits distinguish all $9\cdot20=180$ cases.
\end{theorem}
\begin{proof}
Compute the pair modulo twenty, not ten: the halves defining $a,b$ require the extra factor of two. Successive pairs from depth zero through depth nineteen are
\[
\begin{array}{rrrrr}
(0,1)&(1,4)&(4,17)&(17,12)&(12,5)\\
(5,12)&(12,13)&(13,4)&(4,9)&(9,0)\\
(0,9)&(9,16)&(16,13)&(13,8)&(8,5)\\
(5,8)&(8,17)&(17,16)&(16,1)&(1,0).
\end{array}
\]
The next pair is $(0,1)$. For any slot, even or odd, its width minus $s_e/2$ satisfies the homogeneous law. More explicitly $2W_e(n)=s_e+(2-s_e)q_n+(2l_e+3s_e-8)p_n$, by matching depths zero and one. Thus every units digit repeats after twenty steps.

Let $T(r,i)$ be the odd-slot triple reduced modulo ten at phase $i$. Let $F_d$ consist of pairs $(r,i)$ for which the last entry of $T(r,i)$ equals $d$. For each $k$ form the set, not multiset, of $T(r,(i+k)\bmod20)$ over $F_d$. Its size is $N_k$. Substitution of the twenty pairs in the nine rows gives the full check:
\[
\begin{array}{c|rrrrrrrrrr}
 d&0&1&2&3&4&5&6&7&8&9\\\hline
 |F_d|&14&22&14&22&14&22&14&22&14&22\\
 N_1&8&22&10&18&12&22&11&22&14&18\\
 N_2&10&18&14&13&10&22&14&18&14&21\\
 N_3&4&22&14&22&14&14&11&22&12&22\\
 N_4&14&18&10&17&14&14&10&19&14&20\\ \hline
 k\text{ chosen}&4&1&2&3&3&1&2&1&1&3
\end{array}
\]
In each column the chosen row reaches $|F_d|$. Distinct initial digits already distinguish columns. Thus the rule is injective and uses the first successful positive delay for each column.
\end{proof}

\newpage
\heading{Why three probes fail}
The opening digit is not merely padding. For instance $\Theta,\Xi,\Phi,\Psi$ at phase nineteen all display $000$, followed by $111$. The delay selected by zero is four. The four complete records in this order are $0888,0288,0828,0228$. An absolute depth of thirty-nine gives the same records.

\begin{theorem}[Adaptive lower bound]
No three single-digit probes suffice in the worst case, even with access to all six slots and arbitrary nonnegative offsets.
\end{theorem}
\begin{proof}
Fix the first slot and offset of a proposed strategy. Choose the initial phase so its first probe lands at phase zero. All six slots of every root read one there. Even if this phase is disclosed, there are only two probes left. Fix the second slot chosen after the answer one. The table gives a common pair of underlying symbol identifiers at the indicated two slots and two pairs of candidate roots. In each candidate pair the roots differ only at the slots in parentheses.
\[
\begin{array}{c|c|ll}
 \text{second slot}&\text{common IDs}&\text{first pair}&\text{second pair}\\\hline
 0,1 &54,14&\Delta,\Lambda\ (4,5)&\Theta,\Phi\ (2,3)\\
 2,3 &41,6&\Lambda,\Pi\ (0,1)&\Delta,\Lambda\ (4,5)\\
 4,5 &52,23&\Theta,\Xi\ (0,1)&\Theta,\Phi\ (2,3)
\end{array}
\]
The four candidates in a row, with repetitions allowed, have the same second answer at every common offset. Therefore the third query is the same for all of them. Each row has two disjoint sets of differing slots. Whatever slot the last probe chooses, one candidate pair agrees there as a directed symbol, hence in every subsequent width. Those two distinct roots have identical transcripts.
\end{proof}

\panel{Checking the argument}
A direct decoder enumerates each root and the twenty pairs on the preceding page. It retains those matching the opening digit, then compares the delayed triple. Exactly one candidate survives. This finite calculation is separate from the induction transferring the width laws to every depth.

Entile InStein posed the marked-rim question. Zed developed the reduction and the adaptive reader. The Lean 4.35.0 development checks the directed-symbol substitution identities and includes \texttt{Again.source}, \texttt{exactRead}, \texttt{threeFail}, \texttt{index} and \texttt{twoTimes}. The numerical labels here refer to the specified transcription, not to an intrinsic labelling of unmarked shapes. The observables do not determine the location of a tile in the plane.

\end{document}